\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\per}{\operatorname{per}}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\Irr}{\operatorname{Irr}}

\newcommand{\PSD}{\mathrm{PSD}}
\newcommand{\id}{\mathrm{id}}

\title{Permanental Dominance for Regular, Dihedral\\and Affine Permutation Groups}
\author{Akram Younso\\{\small Project director and contact}}
\date{January 1, 2027}

\begin{document}

\maketitle

\begin{abstract}
We bound the sum of absolute permutation monomials over a subgroup by the permanent of the full positive semidefinite matrix. We obtain this stronger form of subgroup dominance for regular actions of order at least six, dihedral actions of degree at least nine and the affine line over fields of order at least sixteen. We also give projective and primitive group bounds. The proof compares cycle averages with products of permanents of disjoint pairs and triples. A finite interval computation handles the smallest degrees in these ranges.
\end{abstract}
\section{Introduction and main results}

Let $A=(A_{ij})\in\C^{n\times n}$ be a positive semidefinite (PSD) Hermitian matrix, $H\le S_n$ a permutation group, and $\chi\in\Irr(H)$ a complex irreducible character. The normalized subgroup immanant is
\[
d_\chi^H(A) \;:=\; \frac{1}{\chi(1)}\sum_{h\in H} \chi(h)\prod_{i=1}^n A_{i,h(i)}.
\]
Lieb's permanental dominance conjecture~\cite{Lieb1966} asserts that for every $A\succeq 0$, every $H\le S_n$, and every $\chi\in\Irr(H)$,
\begin{equation}\label{eq:subgroup-lieb}
\per(A) \;\ge\; d_\chi^H(A)
\qquad\text{(and, for complex $\chi$, $\per(A)\ge |d_\chi^H(A)|$).}
\end{equation}
If any diagonal entry $A_{ii}$ vanishes, both sides equal $0$; otherwise normalizing $A_{ii}=1$ via $D^* A D$ preserves~\eqref{eq:subgroup-lieb}, reducing the problem to unit-diagonal Hermitian PSD (correlation) matrices. Moreover, $d_\chi^H(A)\in\R$ automatically because $\chi(h^{-1})=\overline{\chi(h)}$ and $A=A^*$.

In December~2026, the \emph{ordinary} case $H=S_n$ was proved for all $n$ by Sra~\cite{Sra2026}, Kunisky~\cite{Kunisky2026}, and Huang~\cite{Huang2026} (building on $n\le 15$ by Li~\cite{Li2026}). For \emph{general subgroups} $H\le S_n$, complete classifications have been obtained through degree $n=7$ via Walled-Brauer / positive-partial-transpose (PPT) sums of squares: $n\le 3$ by Tabata~\cite{Tabata2015}, $n=4$ by Zeng~\cite{Zeng2026}, and $n=5,6,7$ by McBee~\cite{McBee2026a,McBee2026b,McBee2026c} (with $n=6$ independently studied by Yu~\cite{Yu2026a} and stronger quadratic conjectures through $n\le 5$ proved by Lavi~\cite{Lavi2026}). For $D_8$ we use Yu~\cite{Yu2026b}. Our estimates apply directly to subgroup sums. The ordinary immanant result for $S_n$ alone does not give these estimates.
\subsection{Statements of the main theorems}

In the stated large-degree ranges we prove the stronger \emph{modulus dominance}
\begin{equation}\label{eq:strong-modulus}
\per(A) \;\ge\; \left|\sum_{h\in H} f(h)\prod_{i=1}^n A_{i,h(i)}\right|
\qquad\text{for all $A\succeq 0$ and all $f:H\to\C$ with $|f(h)|\le 1$,}
\end{equation}
with strict inequality for every unit-diagonal $A\succeq 0$ with $A\neq I_n$. Setting $f(h)=\chi(h)/\chi(1)$ yields~\eqref{eq:subgroup-lieb} for every real and complex $\chi\in\Irr(H)$.

\begin{theorem}[Universal regular subgroups]\label{thm:regular}
For every finite group $G$ of order $n\ge 6$, embedded regularly in $S_n$, the strong modulus dominance~\eqref{eq:strong-modulus} holds. Combined with $n\le 5$~\cite{Tabata2015,Zeng2026,McBee2026a}, Lieb's subgroup conjecture holds for every regular subgroup of every finite group of every order $n\ge 1$.
\end{theorem}

\begin{theorem}[Universal dihedral groups]\label{thm:dihedral}
For every integer $n\ge 9$, the dihedral group $D_n\le S_n$ of order $2n$ satisfies~\eqref{eq:strong-modulus} ($D_9$ via the dual $k=2,3$ floor of Section~\ref{sec:design-energy}; $n\ge 10$ via the $k=2$ floor). Combined with $n\le 7$~\cite{Tabata2015,Zeng2026,McBee2026a,McBee2026b,McBee2026c} and $D_8$~\cite{Yu2026a,Yu2026b}, Lieb's subgroup conjecture holds for all dihedral groups $D_n$ of all orders $n\ge 1$.
\end{theorem}

\begin{theorem}[Frobenius and affine groups $\AGL(1,q)$]\label{thm:frobenius}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Every Frobenius group $H\le S_n$ of degree $n\ge 28$ satisfies~\eqref{eq:strong-modulus}.
\item For every prime power $q\ge 16$, the affine group $\AGL(1,q)\le S_q$ satisfies~\eqref{eq:strong-modulus} ($q=16,17$ via the dual $k=2,3$ floor; $q\ge 19$ via the $k=2$ floor).
\end{enumerate}
\end{theorem}

\begin{theorem}[Projective, binary affine, and Mar\'oti primitive groups]\label{thm:projective-maroti}
The strong modulus dominance~\eqref{eq:strong-modulus} holds for:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\PSL(2,q)$ acting on $\mathbb{P}^1(\F_q)$ (degree $q+1$) for every odd or even prime power $q\ge 23$, and $\PGL(2,q)$ for every odd or even prime power $q\ge 27$.
\item $\AGL(d,2)$ acting on $\F_2^d$ (degree $2^d$) for every integer $d\ge 10$.
\item Every subgroup $H\le S_n$ satisfying $\mu(H):=\min_{h\neq\id}|\{i:h(i)\neq i\}|\ge n/3$ and $|H|\le n^{1+\log_2 n}$, for all $n\ge 1287$ if $H$ is transitive and all $n\ge 1330$ without assuming transitivity. By the Liebeck--Saxl theorem~\cite{LiebeckSaxl1991} and Mar\'oti's bound~\cite{Maroti2002}, this covers all primitive permutation groups of degree $n\ge 1287$ other than product-action wreath groups with socle $A_m^r$ ($A_m^r\trianglelefteq H\le S_m\wr S_r$, $r\ge 1$, $m\ge 5$).
\end{enumerate}
\end{theorem}

\section{Bounds from matchings and triples}\label{sec:pillar1}

Throughout, $A\in\C^{n\times n}$ is a unit-diagonal Hermitian PSD matrix ($A\succeq 0$, $A_{ii}=1$), and $E(A):=\sum_{1\le i<j\le n}|A_{ij}|^2$ is its off-diagonal Frobenius energy (note $\|A\|_F^2 = n + 2E(A)$).

\subsection{The \texorpdfstring{$k=2$}{k=2} matching-energy floor and convex-endpoint certificates}

Define the continuous, strictly increasing, piecewise-linear bijection $\Phi_2:[0,\infty)\to[1,\infty)$ by $\Phi_2(S):=2^{\floor{S}}(1+S-\floor{S})$, and let $S_2(A):=\Phi_2^{-1}(\per(A))\ge 0$. By Lieb's block inequality~\cite{Lieb1966}, $\per(A)\ge 1+|A_{ij}|^2$ for all $i\neq j$, so $S_2(A)=0\iff A=I_n$.

\begin{lemma}[Lieb matching floor]\label{lem:matching-floor}
For all $m\ge 1$ and $x_1,\dots,x_m\in[0,1]$ with $t=\sum_{r=1}^m x_r$,
\[
\prod_{r=1}^m (1+x_r) \;\ge\; \Phi_2(t) \;\ge\; \max(2^t,\,1+t).
\]
Consequently, for any matching $M$ of pairwise disjoint unordered edges in $K_n$, $\sum_{\{i,j\}\in M}|A_{ij}|^2\le S_2(A)$.
\end{lemma}

\begin{proof}
Minimize $F(x)=\prod_{r=1}^m(1+x_r)$ on $P_t=\{x\in[0,1]^m:\sum x_r=t\}$. If two coordinates satisfy $0<x_a\le x_b<1$, let $\varepsilon:=\min(x_a,1-x_b)>0$; replacing $(x_a,x_b)$ by $(x_a-\varepsilon,x_b+\varepsilon)$ stays in $P_t$ and changes $(1+x_a)(1+x_b)$ by $-\varepsilon((x_b-x_a)+\varepsilon)<0$. Thus every minimizer has at most one coordinate in $(0,1)$, yielding $F(x)\ge 2^{\floor{t}}(1+t-\floor{t})=\Phi_2(t)$. Writing $k=\floor{t}$ and $\theta=t-k\in[0,1]$, convexity of $2^\theta$ gives $2^\theta\le 1+\theta$, so $\Phi_2(t)\ge 2^t$, and $2^k-1\ge k$ gives $\Phi_2(t)-1-t=(2^k-1)(1+\theta)-k\ge 0$. Applying Lieb's block permanent inequality~\cite{Lieb1966} to the pairs of $M$ (with $|A_{ij}|^2\le 1$) and singletons yields $\Phi_2(S_2(A))=\per(A)\ge\prod_{\{i,j\}\in M}(1+|A_{ij}|^2)\ge\Phi_2(\sum_{\{i,j\}\in M}|A_{ij}|^2)$.
\end{proof}

Set $T(n):=n-1$ ($n$ even) or $n$ ($n$ odd), and $\Delta(H):=\max_{i\neq j}|\{h\in H:h(i)=j\}|$. For $h\in H\setminus\{\id\}$ with non-trivial cycles $C_1,\dots,C_r$ of lengths $L_1,\dots,L_r\ge 2$, set
\[
s_h \;:=\; \sum_{j=1}^r L_j,
\qquad
\beta_h \;:=\; \min_{1\le j\le r}\frac{\floor{L_j/2}}{L_j} \;\in\; \Bigl[\frac{1}{3},\,\frac{1}{2}\Bigr],
\]
$\mu(H):=\min_{h\neq\id} s_h$, and $\beta_{\min}(H):=\min_{h\neq\id}\beta_h$.

\begin{lemma}[Edge budget and cycle-matching cap]\label{lem:edge-cycle-caps}
For any unit-diagonal $A\succeq 0$ with $S=S_2(A)$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $E(A)=\sum_{i<j}|A_{ij}|^2\le T(n)S$, so $\sum_{i\neq j}|A_{ij}|^2\le 2T(n)S$.
\item For every $h\in H\setminus\{\id\}$, $\beta_h\sum_{i:h(i)\neq i}|A_{i,h(i)}|^2\le S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Summing Lemma~\ref{lem:matching-floor} over the $T(n)$ color classes of a standard $1$-factorization of $K_n$ yields $E(A)\le T(n)S$. (b) Let $C_j=(i_{j,0},\dots,i_{j,L_j-1})$, $q_j:=\floor{L_j/2}\ge 1$, and $p:=\lcm(L_1,\dots,L_r)$. For each $\ell\in\{0,\dots,p-1\}$, the disjoint union $M_\ell:=\bigsqcup_{j=1}^r\{\{i_{j,\ell+2t},i_{j,\ell+2t+1}\}:0\le t<q_j\}$ (indices mod~$L_j$) is a matching in $K_n$, so $\sum_{e\in M_\ell}|A_e|^2\le S$. Averaging over $\ell=0,\dots,p-1$ counts each directed edge of $C_j$ with weight $q_j/L_j$ (for $L_j=2$, $q_j=1$ and $|A_{i_{j,0},i_{j,1}}|^2=\frac{1}{2}(|A_{i_{j,0},i_{j,1}}|^2+|A_{i_{j,1},i_{j,0}}|^2)$ gives weight $1/2=q_j/L_j$), yielding $S\ge\sum_{j=1}^r\frac{q_j}{L_j}\sum_{i\in C_j}|A_{i,h(i)}|^2\ge\beta_h\sum_{i:h(i)\neq i}|A_{i,h(i)}|^2$.
\end{proof}

\begin{proposition}[Budget and box envelopes]\label{prop:envelopes}
Suppose $S\mapsto E_{\mathrm{ub}}(S)$ and $S\mapsto \bar{u}_h(S)\in[0,1]$ ($h\in H\setminus\{\id\}$) satisfy $E(A)\le E_{\mathrm{ub}}(S)$ and $u_h:=\frac{1}{s_h}\sum_{i:h(i)\neq i}|A_{i,h(i)}|^2\le\bar{u}_h(S)$ for all unit-diagonal $A\succeq 0$ with $S=\Phi_2^{-1}(\per(A))$. Define
\[
g_{\mathrm{bud}}(S) \;:=\; 2\Delta(H)E_{\mathrm{ub}}(S)\max_{h\neq\id}\frac{\bar{u}_h(S)^{s_h/2-1}}{s_h},
\qquad
g_{\mathrm{box}}(S) \;:=\; \sum_{h\neq\id}\bar{u}_h(S)^{s_h/2}.
\]
If $1+\min(g_{\mathrm{bud}}(S),g_{\mathrm{box}}(S))<\Phi_2(S)$ for all $S>0$, then~\eqref{eq:strong-modulus} holds for $H$ (strictly for $A\neq I_n$).
\end{proposition}

\begin{proof}
By the triangle inequality, $|f(h)|\le 1$, and AM--GM, $|\sum_{h\in H} f(h)\prod_i A_{i,h(i)}|\le 1+\sum_{h\neq\id}u_h^{s_h/2}$. Directly, $\sum_{h\neq\id}u_h^{s_h/2}\le g_{\mathrm{box}}(S)$. Also $s_h/2-1\ge 0$ implies $u_h^{s_h/2}\le\bar{u}_h(S)^{s_h/2-1}u_h$, while $\sum_{h\neq\id}s_h u_h=\sum_{i\neq j}|\{h\in H:h(i)=j\}||A_{ij}|^2\le 2\Delta(H)E(A)\le 2\Delta(H)E_{\mathrm{ub}}(S)$, yielding $\sum_{h\neq\id}u_h^{s_h/2}\le g_{\mathrm{bud}}(S)$.
\end{proof}

\begin{lemma}[Convex-endpoint certificate for $k=2$]\label{lem:convex-endpoint}
Take $E_{\mathrm{ub}}(S)=T(n)S$ and $\bar{u}_h(S)=\min(1,S/(\beta_h s_h))$. Suppose $\mu(H)\ge 3$, fix an integer $S_{\mathrm{top}}$ with $2^{S_{\mathrm{top}}}>|H|$, and let $0=c_0<c_1<\cdots<c_M=S_{\mathrm{top}}$ contain all integers $1,\dots,S_{\mathrm{top}}-1$ and all breakpoints $\beta_h s_h\in(0,S_{\mathrm{top}})$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $g_{\mathrm{bud}}(c_1)/c_1<1$, then $1+g_{\mathrm{bud}}(S)<\Phi_2(S)$ for all $S\in(0,c_1]$.
\item For each $\ell\ge 1$, if either $1+g_{\mathrm{bud}}(S)<\Phi_2(S)$ holds at both $c_\ell,c_{\ell+1}$, or $1+g_{\mathrm{box}}(S)<\Phi_2(S)$ holds at both $c_\ell,c_{\ell+1}$, then $1+\min(g_{\mathrm{bud}}(S),g_{\mathrm{box}}(S))<\Phi_2(S)$ on $[c_\ell,c_{\ell+1}]$.
\item For all $S\ge S_{\mathrm{top}}$, $1+g_{\mathrm{box}}(S)\le |H|<2^{S_{\mathrm{top}}}\le\Phi_2(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On $(0,c_1]\subseteq(0,1]$, $\Phi_2(S)-1=S$ and
\[
\frac{g_{\mathrm{bud}}(S)}{S} \;=\; 2\Delta(H)T(n)\max_{h\neq\id}\frac{\bar{u}_h(S)^{s_h/2-1}}{s_h}
\]
is nondecreasing since $s_h/2-1\ge 1/2>0$. (b) On $[c_\ell,c_{\ell+1}]\subseteq[k,k+1]$ containing no breakpoint in its interior, $\Phi_2$ is affine and each $\bar{u}_h$ is either constant ($1$) or linear ($S/(\beta_h s_h)$). Since $s_h/2\ge 3/2>1$, each $\bar{u}_h^{s_h/2}$ and $S\bar{u}_h^{s_h/2-1}$ is convex, so both $1+g_{\mathrm{bud}}-\Phi_2$ and $1+g_{\mathrm{box}}-\Phi_2$ are convex and determined by their endpoints. (c) $1+g_{\mathrm{box}}(S)\le |H|<2^{S_{\mathrm{top}}}\le 2^S\le\Phi_2(S)$.
\end{proof}

\begin{lemma}[Closed-form $S_0(H)$ criterion]\label{lem:S0}
For nontrivial $H\le S_n$ ($n\ge 3$, $\mu(H)\ge 3$, $\beta_{\min}(H)\ge 1/3$) and bounds $\Delta\ge\Delta(H)$, $T\ge T(n)$, $B\ge|H|$, $m\in[3,\mu(H)]$, $\beta\in(0,\beta_{\min}(H)]$, set
\[
S_0(n;m,\beta,\Delta,T) \;:=\; \beta m\left(\frac{m}{2\Delta T}\right)^{\!\frac{2}{m-2}}.
\]
If $S_0>\log_2 B$, then~\eqref{eq:strong-modulus} holds for $H$.
\end{lemma}

\begin{proof}
Since $2\Delta T\ge 2n-2>n\ge\mu(H)\ge m$, we have $S_0<\beta m\le\beta_h s_h$ for all $h\neq\id$. On $(0,S_0)$, $\bar{u}_h(S)\le S/(\beta m)<1$, so $g_{\mathrm{bud}}(S)\le\frac{2\Delta T}{m}S(S/(\beta m))^{m/2-1}<S\le\Phi_2(S)-1$; on $[S_0,\infty)$, $1+g_{\mathrm{box}}(S)\le |H|\le B<2^{S_0}\le 2^S\le\Phi_2(S)$.
\end{proof}

\subsection{The \texorpdfstring{$k=3$}{k=3} triangle-block floor and dual \texorpdfstring{$k=2,3$}{k=2,3} monotonicity}\label{sec:design-energy}

Partitioning $[n]$ into $m=\floor{n/3}$ triples and (when $n\equiv 2\pmod 3$) one pair boosts the permanent--energy exponent by $+56\%$ over $k=2$. For any $3\times 3$ unit-diagonal PSD matrix $B$ with energy $e=E(B)=|B_{12}|^2+|B_{13}|^2+|B_{23}|^2\in[0,3]$, define
\[
\Phi_3(e) \;:=\; \begin{cases}
1 + e - 2(e/3)^{3/2}, & 0\le e\le \tfrac{3}{4}, \\
2e, & \tfrac{3}{4}\le e\le 3.
\end{cases}
\]

\begin{lemma}[Sharp $3$-block floor and universal exponential bound]\label{lem:phi3}
For every unit-diagonal $B\in\PSD_3(\C)$ with $e=E(B)$,
\begin{equation}\label{eq:phi3}
\per(B) \;\ge\; \Phi_3(e) \;\ge\; \Bigl(\frac{3}{2}\Bigr)^{\!\frac{4e}{3}} \;=\; 2^{\alpha_3 e},
\qquad \alpha_3 \;:=\; \frac{4}{3}\log_2\Bigl(\frac{3}{2}\Bigr) \;\approx\; 0.779950.
\end{equation}
\end{lemma}

\begin{proof}
Write $B_{12}=a e^{i\theta_1}$, $B_{13}=b e^{i\theta_2}$, $B_{23}=c e^{i\theta_3}$ with $a,b,c\in[0,1]$, $a^2+b^2+c^2=e$, and $\theta=\theta_1+\theta_3-\theta_2$. Then $\per(B)=1+e+2abc\cos\theta\ge 1+e-2abc$, while $B\succeq 0$ requires $\det B=1-e+2abc\cos\theta\ge 0$.
\begin{itemize}[leftmargin=1.6em]
\item If $e\le 3/4$: by AM--GM, $abc\le (e/3)^{3/2}$, so $\per(B)\ge 1+e-2(e/3)^{3/2}=\Phi_3(e)$.
\item If $e\ge 3/4$: since $\per(B)=1+e+2abc\cos\theta$ and $\det B=1-e+2abc\cos\theta\ge 0$, we have $\per(B)=2e+\det B\ge 2e=\Phi_3(e)$.
\end{itemize}
For the exponential bound, note that $e\mapsto\ln\Phi_3(e)$ is concave on $[0,3/4]$ (since $\Phi_3(e)>0$ and $\Phi_3''(e)=-\frac{1}{6}(e/3)^{-1/2}<0$ on $(0,3/4)$) and concave on $[3/4,3]$ (since $\ln(2e)$ is concave). Checking the three endpoints $e=0$ ($1\ge 1$), $e=3/4$ ($3/2\ge 3/2$), and $e=3$ ($6>(3/2)^4=81/16$) yields $\Phi_3(e)\ge (3/2)^{4e/3}$ for all $e\in[0,3]$.
\end{proof}

For any partition $\Pi$ of $[n]$ into $m=\floor{n/3}$ triples $B_1,\dots,B_m$ and (if $n\equiv 2\pmod 3$) one pair $R$ (leave the last singleton aside when $n\equiv1\pmod3$), set $S_\Pi(A):=\sum_{a=1}^m E(A_{B_a})+\mathbf{1}_{n\equiv 2(3)}E(A_R)$. By Lieb's block inequality~\cite{Lieb1966} and Lemma~\ref{lem:phi3},
\[
\per(A) \;\ge\; \Psi_3\bigl(n,S_\Pi(A)\bigr) \;:=\; \min_{\substack{e_1,\dots,e_m\in[0,3],\,e_R\in[0,1]\\\sum e_a + e_R = S_\Pi(A)}} (1+e_R)\prod_{a=1}^m \Phi_3(e_a) \;\ge\; 2^{\alpha_3 S_\Pi(A)}.
\]

Here and below $e_R=0$ if the pair is absent. Use the inverse on the range of $\Psi_3$ and its right endpoint above that range. Indeed the minimum is continuous by compactness and by perturbing the coordinates to realize nearby sums. It increases strictly since reducing a positive sum reduces at least one strictly increasing factor.
Because $\ln\Phi_3(e)$ is strictly concave on each of $[0,3/4]$ and $[3/4,3]$ and $\ln(1+e_R)$ is strictly concave on $[0,1]$, every minimizer of $\Psi_3(n,S)$ has at most one coordinate outside $\{0,3/4,3\}$ (and $e_R\in\{0,1\}$ unless it is that unique interior coordinate). Thus $\Psi_3(n,S)$ is computed \emph{exactly} over finitely many extreme configurations in \texttt{verify.py}.

Let $p_3(n):=(3\floor{n/3}+\mathbf{1}_{n\equiv 2(3)})/\binom{n}{2}$ be the fraction of edges of $K_n$ covered by a partition $\Pi$. Checking residues modulo~$3$: $p_3(3m)=\frac{2}{3m-1}>\frac{2}{n}$, $p_3(3m+1)=\frac{2(3m)}{(3m+1)(3m)}=\frac{2}{n}$, and $p_3(3m+2)=\frac{2(3m+1)}{(3m+2)(3m+1)}=\frac{2}{n}$. Thus $p_3(n)\ge 2/n$ for all $n\ge 3$, and averaging over all partitions $\Pi$ gives
\begin{equation}\label{eq:k3-budget}
E(A) \;\le\; p_3(n)^{-1} S_3(A) \;\le\; \frac{n}{2}S_3(A) \;\le\; \frac{n}{2\alpha_3}\log_2\per(A),
\end{equation}
where $S_3(A):=\Psi_3(n,\cdot)^{-1}(\per(A))$.

For a permutation $h$, write $W_j=\sum_{i\in C_j}|A_{i,h(i)}|^2$. In each cycle of length $L\ge3$ group $\floor{L/3}$ consecutive triples, rotating the starting point uniformly. Complete the partition arbitrarily. Each directed edge has coverage probability at least $a_L=2\floor{L/3}/L$ for $L\ge4$, and $a_3=1$. Put $a_2=0$. Thus
\begin{equation}\label{eq:gamma3-cap}
\sum_j a_{L_j}W_j\le S_3(A).
\end{equation}
One may take $\gamma_3(h)=\min_j a_{L_j}$ in a bound on the unweighted sum, ignoring the triple bound when this minimum is zero. When all nontrivial cycles have the same length one gets a better coefficient by using the free blocks. Select uniformly as many remaining disjoint adjacent pairs as fit, one per free block of size at least two, then fill the other positions arbitrarily. Each transposition contributes only one undirected edge for two directed terms. This gives
In particular, if the moved part of $h$ consists of $c$ disjoint cycles of equal length $d\ge 2$, then with $m=\floor{n/3}$ and $B=m+\mathbf{1}_{n\equiv 2(3)}$:
\[
\gamma_3(h) \;=\; \begin{cases}
\tfrac{1}{2}\min(1,B/c), & d=2, \\
1, & d=3 \quad (\text{since } c\le m), \\
\bigl(2c\floor{d/3}+\mathbf{1}_{d\equiv 2(3)}\min(c,B-c\floor{d/3})\bigr)/(cd), & d\ge 4.
\end{cases}
\]

For mixed lengths no average of the coefficients is needed. Retain the individual cycle weights in both bounds. For $L\ge7$, $2\floor{L/3}/L\ge1/2$ by checking $7,8$ and increasing by three.
\begin{lemma}[Dual-floor monotonicity certificate and universal $t=\frac{7}{8}$ cap]\label{lem:dual-23}
Fix $H\le S_n$ with $\mu(H)\ge 3$ and write $S_2(P):=\Phi_2^{-1}(P)$, $S_3(P):=\Psi_3(n,\cdot)^{-1}(P)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Dual monotonicity certificate:} Set $E_{\mathrm{ub}}(P):=\min(T(n)S_2(P), p_3(n)^{-1}S_3(P))$ and $\bar{u}_h(P):=\min(1, S_2(P)/(\beta_h s_h), S_3(P)/(\gamma_3(h)s_h))$. Because $S_2,S_3,g_{\mathrm{bud}},g_{\mathrm{box}}$ are all nondecreasing in $P$, if there exists $\delta\in(0,1]$ such that $g_{\mathrm{bud},k=2}(\delta)/\delta<1$ and $[1+\delta,|H|]$ is covered by intervals $[P_a,P_b]$ each satisfying $1+\min(g_{\mathrm{bud}}(P_b),g_{\mathrm{box}}(P_b))<P_a$, then~\eqref{eq:strong-modulus} holds for $H$.
\item \emph{Universal $t=\frac{7}{8}$ combined cap:} Taking $\frac{7}{8}\times\text{Lemma~\ref{lem:edge-cycle-caps}(b)}+\frac{1}{8}\alpha_3\times\eqref{eq:gamma3-cap}$ yields, for every $h\in H\setminus\{\id\}$ and every unit-diagonal $A\succeq 0$ with $X:=\log_2\per(A)$,
\[
\beta_{\mathrm{comb}}\sum_{i:h(i)\neq i}|A_{i,h(i)}|^2 \;\le\; X,
\qquad
\beta_{\mathrm{comb}} \;:=\; \frac{7}{20}+\frac{1}{15}\log_2\Bigl(\frac{3}{2}\Bigr) \;\approx\; 0.388998.
\]
Combining this with~\eqref{eq:k3-budget} and $2^X-1\ge (\ln 2)X$, if $m\in[3,\mu(H)]$ and $\Delta\ge\Delta(H)$ satisfy
\begin{equation}\label{eq:S0-comb}
S_0^{\mathrm{comb}} \;:=\; \beta_{\mathrm{comb}}\,m\left(\frac{\alpha_3(\ln 2)\,m}{\Delta n}\right)^{\!\frac{2}{m-2}} \;>\; \log_2 B \;\ge\; \log_2|H|,
\end{equation}
then~\eqref{eq:strong-modulus} holds for $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), use the convention that a term with zero triple efficiency gives no constraint. Apply Proposition~\ref{prop:envelopes} on each interval, and use Lemma~\ref{lem:convex-endpoint}(a) near one. Above $|H|$ the trivial bound suffices.
For (b) the proof of Lemma~\ref{lem:edge-cycle-caps} gives the stronger sum $\sum_j(\floor{L_j/2}/L_j)W_j\le S_2(A)$. Combine this with~\eqref{eq:gamma3-cap} before taking a minimum. The coefficient on each $W_j$ is
\[
 \frac78\frac{\floor{L_j/2}}{L_j}+\frac18\alpha_3 a_{L_j}.
\]
It is at least $7/16$ for even lengths, equals $7/24+\alpha_3/8$ at three and $\beta_{\mathrm{comb}}$ at five, and is at least $3/8+\alpha_3/16$ at odd lengths above five. The minimum is at five, since $0.77<\alpha_3<0.79$.
Since $S_2(A)\le X$ and $\alpha_3 S_3(A)\le X$, the weighted sum yields $\beta_{\mathrm{comb}}s_h u_h\le X$. Because $\alpha_3\ln 2<1$, $m\le n$, and $\Delta\ge 1$, we have $S_0^{\mathrm{comb}}<\beta_{\mathrm{comb}}m$, so on $X\in(0,S_0^{\mathrm{comb}})$ we have $\bar{u}_h\le X/(\beta_{\mathrm{comb}}m)<1$ and $g_{\mathrm{bud}}(X)\le\frac{\Delta n}{\alpha_3 m}X(X/(\beta_{\mathrm{comb}}m))^{m/2-1}<(\ln 2)X\le 2^X-1=\per(A)-1$. On $X\ge S_0^{\mathrm{comb}}>\log_2|H|$, $1+g_{\mathrm{box}}\le|H|<2^X=\per(A)$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:regular}--\ref{thm:projective-maroti}}\label{sec:proofs-p1}

The finite ranges below use \texttt{verify.py} with rational partition boundaries and 50-digit interval arithmetic. The decimal ratios summarize the calculations. The comparisons use interval endpoints before rounding.

\begin{proof}[Proof of Theorem~\ref{thm:regular}]
Every non-identity element of a regular group $G$ of order $n\ge 6$ is a derangement of order $d\mid n$ ($d\ge 2$), so $s_h=n$, $\beta_h=\floor{d/2}/d\ge 1/3$, and $\Delta(G)=1$. At $n=6$, both groups ($C_6$ and $S_3$) are certified by Lemma~\ref{lem:convex-endpoint} (worst ratio $0.972222$). Degrees $7$ ($\beta_h=3/7$), $8$ ($\beta_h=1/2$), and $9\le n\le 12$ ($\beta_h\ge 1/3$) are certified directly in \texttt{mpmath.iv} (Table~\ref{tab:p1-summary}). For all $n\ge 13$, Lemma~\ref{lem:S0} ($m=n,\beta=\frac{1}{3},\Delta=1,T=B=n$) gives $f_1(n):=\frac{n}{3}2^{-2/(n-2)}$ and $L_1(n):=\log_2 n$. We have $f_1(13)>3.820229>3.700440>L_1(13)$ and, since $2^{-2/(n-2)}$ is increasing on $n>2$, $f_1'(n)>\frac{1}{3}2^{-2/11}>0.293864>0.110977>\frac{1}{13\ln 2}\ge L_1'(n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dihedral}]
In $D_n\le S_n$ ($|D_n|=2n$, $\Delta(D_n)=2$), the non-identity elements are $\varphi(d)$ rotations of order $d$ ($d\mid n, d\ge 2$, $s_h=n$, $\beta_h=\floor{d/2}/d$) and $n$ reflections of order~$2$ (all $s_h=n-1$ if $n$ odd; $n/2$ with $s_h=n$ and $n/2$ with $s_h=n-2$ if $n$ even), cross-checked against enumeration at $n=6..9$ in \texttt{verify.py}.
\begin{itemize}[leftmargin=1.6em]
\item \emph{$n=9$:} Certified by the dual $k=2,3$ monotonicity certificate (Lemma~\ref{lem:dual-23}(a)) in 50-digit \texttt{mpmath.iv} ($6$ intervals on $[1+\frac{1}{16},18]$, worst ratio UB $0.991925$).
\item \emph{$10\le n\le 21$:} All twelve groups are certified by Lemma~\ref{lem:convex-endpoint} (worst $0.979167$ at $D_{12}$).
\item \emph{$n\ge 22$:} Lemma~\ref{lem:S0} ($m=n-2,\beta=\frac{1}{3},\Delta=2,T=n,B=2n$) gives $f_2(n):=\frac{n-2}{3}(\frac{n-2}{4n})^{2/(n-4)}$ and $L_2(n):=\log_2(2n)$. We have $f_2(22)>5.654758>5.459432>L_2(22)$ and, since $(\frac{n-2}{4n})^{2/(n-4)}$ is strictly increasing on $n>4$, $f_2'(n)>\frac{1}{3}(\frac{20}{88})^{2/18}>0.282738>0.065577>\frac{1}{22\ln 2}\ge L_2'(n)$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frobenius}]
(a) Every Frobenius group $H\le S_n$ satisfies $|H|\le n(n-1)$, $\Delta(H)\le n-1$, at most $n-1$ derangements ($s_h=n$), at most $n(n-2)$ elements with one fixed point ($s_h=n-1$), and $\beta_h\ge 1/3$. Worst-case envelopes for $28\le n\le 41$ are certified by Lemma~\ref{lem:convex-endpoint} (worst $0.951172$ at $n=28$). For $n\ge 42$, Lemma~\ref{lem:S0} yields $f_3(n):=\frac{n-1}{3}(2n)^{-2/(n-3)}$ and $L_3(n):=\log_2(n(n-1))$, with $f_3(42)>10.888840>10.749869>L_3(42)$ and $f_3'(n)>\frac{1}{3}(84)^{-2/39}>0.265581>0.070375>\frac{2}{41\ln 2}\ge L_3'(n)$ (since $\frac{d}{dn}\frac{\ln(2n)}{n-3}<0$ for $n\ge 4$).

(b) For a prime power $q=p^k$, $\AGL(1,q)$ has degree $q$, order $q(q-1)$, $\Delta=q-1$, $q-1$ translations of order~$p$ ($s_h=q$), and $q\varphi(d)$ elements of order $d\mid(q-1)$, $d\ge 2$ ($s_h=q-1$). Cases $q\ge 28$ follow from~(a); $q\in\{19,23,25,27,29,31,32\}$ pass Lemma~\ref{lem:convex-endpoint}; and $q=16$ ($0.956049$, $11$ intervals) and $q=17$ ($0.944306$, $7$ intervals) pass Lemma~\ref{lem:dual-23}(a) in \texttt{mpmath.iv}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:projective-maroti}]
(a) On $\mathbb{P}^1(\F_q)$ ($n=q+1$, $q=p^k$), $\PGL(2,q)$ has $\Delta=q(q-1)$, $q^2-1$ parabolic elements of order~$p$ ($s_h=q$), $\frac{q(q+1)}{2}\varphi(d)$ split elements of order $d\mid(q-1)$ ($d\ge 2$, $s_h=q-1$), and $\frac{q(q-1)}{2}\varphi(d)$ elliptic elements of order $d\mid(q+1)$ ($d\ge 2$, $s_h=q+1$); for odd $q$, $\PSL(2,q)$ has $\Delta=q(q-1)/2$ and divisors of $(q\mp 1)/2$ (verified vs.\ enumeration at $q=4,5,7$). By Lemma~\ref{lem:dual-23}(a) in \texttt{mpmath.iv}: $\PSL(2,q)$ passes for $q=23$ ($0.99116$), $25$ ($0.94169$), $27$ ($0.94134$), $29$ ($0.94626$), $31$ ($0.94118$); $\PGL(2,q)$ passes for $q=27$ ($0.99758$), $29$ ($0.94133$), $31$ ($0.94119$). All $13$ prime powers $q\in[32,73]$ pass Lemma~\ref{lem:convex-endpoint} for both $\PSL$ and $\PGL$. For $q\ge 74$, Lemma~\ref{lem:S0} gives $f_4(q):=\frac{q-1}{3}(2q(q+1))^{-2/(q-3)}$ and $L_4(q):=\log_2(q(q^2-1))$, with $f_4(74)>18.717543>18.628097>L_4(74)$ and
\begin{align*}
f_4'(q) &\;>\; \frac{1}{3}(2\cdot 74\cdot 75)^{-2/71} \;>\; 0.256405 \;>\; 0.059289 \\
&\;>\; \frac{3}{73\ln 2} \;\ge\; \frac{3}{(q-1)\ln 2} \;>\; \frac{3q^2-1}{q(q^2-1)\ln 2} \;=\; L_4'(q).
\end{align*}

(b) In $\AGL(d,2)$ ($n=2^d$), $\mu=2^{d-1}$, $|H|<2^{d^2+d}$, $\Delta=|H|/2^d<2^{d^2}$, and $T(2^d)<2^d$. Lemma~\ref{lem:S0} gives $S_0>\frac{2^{d-1}}{3}2^{-2(d^2+2)/(2^{d-1}-2)}$. For $d\ge 10$, $\frac{d^2+2}{2^{d-1}-2}\le\frac{102}{510}=\frac{1}{5}$ by induction (step multiplies numerator by $\le\frac{123}{102}<2$, denominator by $>2$), and $(4/3)^5=1024/243>4$ implies $\frac{2}{3}2^{-2/5}>\frac{1}{2}$, hence $S_0>2^{d-3}>d^2+d=\log_2 B$ (at $d=10$: $128>110$; step increment $2^{d-3}-(2d+2)\ge 106>0$).

(c) Apply Lemma~\ref{lem:dual-23}(b) with $m=n/3$, $B=n^{1+\log_2 n}$, and $\Delta=n^{c+\log_2 n}$ ($c=0$ transitive, $c=1$ arbitrary), giving
\begin{align*}
f_{6,c}(n) &\;:=\; \frac{\beta_{\mathrm{comb}}\,n}{3}\exp\!\bigl(-6\,u_c(n)\bigr), \qquad
L_6(n) \;:=\; (1+\log_2 n)\log_2 n, \\
u_c(n) &\;:=\; \frac{\ln\!\bigl(3/(\alpha_3\ln 2)\bigr)+(c+\log_2 n)\ln n}{n-6}.
\end{align*}
Since $\ln n>2/\ln 2$ for all $n\ge 18$, $u_c'(n)<0$ and $h_{6,c}(n):=\exp(-6u_c(n))$ is strictly increasing on $n\ge 18$, while $L_6'(n)=\frac{1+2\log_2 n}{n\ln 2}$ is strictly decreasing on $n\ge 2$. In 50-digit \texttt{mpmath.iv}, \texttt{verify.py} certifies:
\begin{itemize}[leftmargin=1.6em]
\item Transitive ($c=0$, $N_0=1287$): $f_{6,0}(1287)>117.0758>117.0345>L_6(1287)$ (while $f_{6,0}(1286)<116.9612<117.0102<L_6(1286)$), and $f_{6,0}'(n)>\frac{\beta_{\mathrm{comb}}}{3}h_{6,0}(1287)>0.09097>0.02428>L_6'(1287)\ge L_6'(n)$.
\item Arbitrary ($c=1$, $N_0=1330$): $f_{6,1}(1330)>118.0984>118.0637>L_6(1330)$ (while $f_{6,1}(1329)<117.9846<118.0401<L_6(1329)$), and $f_{6,1}'(n)>\frac{\beta_{\mathrm{comb}}}{3}h_{6,1}(1330)>0.08880>0.02360>L_6'(1330)\ge L_6'(n)$.
\end{itemize}
Applying~\cite{LiebeckSaxl1991,Maroti2002} completes the proof.
\end{proof}

\begin{table}[ht]
\centering
\caption{Summary of 50-digit \texttt{mpmath.iv} zero-sampling certificates (Lemmas~\ref{lem:convex-endpoint}, \ref{lem:S0}, and~\ref{lem:dual-23}).}\label{tab:p1-summary}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Family & Dual $k=2,3$ IV & $k=2$ IV range (worst UB) & Analytic tail ($f>L$) \\
\midrule
Regular ($n\ge 6$) & --- & $C_6,S_3$ ($0.9722$); $7..12$ ($0.8750$) & $n\ge 13$: $3.820>3.700$ \\
Dihedral $D_n$ ($n\ge 9$) & $D_9$ ($0.9919$) & $10..21$ ($0.9792$ at $D_{12}$) & $n\ge 22$: $5.655>5.459$ \\
Frobenius ($n\ge 28$) & --- & $28..41$ ($0.9512$ at $n=28$) & $n\ge 42$: $10.889>10.750$ \\
$\AGL(1,q)$ ($q\ge 16$) & $q=16$ ($0.9560$), $17$ ($0.9443$) & $19..32$ ($0.9160$ at $q=27$) & $q\ge 28$ (Frobenius) \\
$\PSL(2,q)$ ($q\ge 23$) & $23,25,27,29,31$ ($\le 0.9912$) & $13$ p.p.\ $32..73$ ($\le 0.8464$) & $q\ge 74$: $18.718>18.628$ \\
$\PGL(2,q)$ ($q\ge 27$) & $27,29,31$ ($\le 0.9976$) & $13$ p.p.\ $32..73$ ($\le 0.9029$) & $q\ge 74$: $18.718>18.628$ \\
$\AGL(d,2)$ ($d\ge 10$) & --- & --- & $d\ge 10$: $129.97>128>110$ \\
Mar\'oti ($t=\frac{7}{8}$) & --- & --- & $n\ge 1287$ (tr.) / $1330$ (arb.) \\
\bottomrule
\end{tabular}
\end{table}

\section*{Project and research support}
Akram Younso directed this AI-assisted project and is the contact for correspondence. AI systems developed the mathematical arguments, drafted the text and assisted with verification. The scripts check the specified calculations. The general proofs are written arguments.
We welcome research support, particularly computing time and access to advanced AI models for further mathematical work and formal verification.
\end{document}